\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black,
  pdftitle={Complete-Mapping Masking: Characterization, Equivalence with IPM and Leakage Squeezing, and Finite-Geometry Limits},
  pdfauthor={Poyi Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\HW}{HW}
\DeclareMathOperator{\HD}{HD}
\DeclareMathOperator{\Dec}{Dec}
\DeclareMathOperator{\id}{id}
\newcommand{\F}{\mathbb{F}}

\title{\textbf{Complete-Mapping Masking:}\\
Characterization, Equivalence with Inner-Product Masking and Leakage Squeezing,\\
and Finite-Geometry Limits on Linear Couplings}

\author{
  Poyi Liu\\
  \small \texttt{pybentz@duck.com}
}

\date{\today}

\begin{document}

\maketitle

\begin{abstract}
We determine exactly what the $2$-share encodings $E_\theta(x;r)=(x-r,\;x+\theta(r))$ over a finite abelian group $G$ can and cannot achieve, algebraically and in coding-theoretic terms. Here $\theta\colon G\to G$ is a \emph{complete mapping} (equivalently, $(x-r,\;x+\theta(r))$ forms a pair of orthogonal Latin squares), and we call the resulting scheme \emph{CM-OLS}. First, we prove that share uniformity, difference uniformity, and sum uniformity hold simultaneously if and only if $\theta$ is a \emph{strong} complete mapping. Second, over prime fields, every linear instantiation $\theta(r)=cr$ is, up to share swap and public rescaling of the secret, exactly $2$-share inner-product masking (IPM), so linear complete mappings yield no security or algebraic advantage over IPM. Over $\F_2^k$, every complete mapping makes each same-index bit pair $(s_{0,i},s_{1,i})$ uniform ($\mathbb{E}[s_{0,i}\land s_{1,i}]=1/4$).

Third, we establish an exact twin correspondence showing that Boolean CM-OLS is leakage squeezing restricted to orthomorphisms, stored in a rotated share basis. We prove that leakage squeezing achieves $x$-independent $\HD(s_0,s_1)$ at all orders if and only if its bijection is an orthomorphism, and give an exact rational Delsarte LP certificate proving that every complete mapping of $\F_2^8$ has dual distance $d(\theta)\le 5$ (security order at most~$4$), versus $d=6$ (security order~$5$) for Nordstrom--Robinson leakage squeezing. Complementary slackness forces every map with $d\ge6$ to have the Nordstrom--Robinson distance distribution, and such a map in leakage squeezing satisfies $\HD\equiv \mathrm{wt}(x)+c\pmod 2$. The same LP/Farkas methodology determines optimal field multipliers ($\gamma=3$, $d=3$ over $\F_{2^4}$; $\gamma=7$, $d=4$ over $\F_{2^6}$) for short-width Boolean complete mappings.

Fourth, we analyze \emph{linear coupling probes} $\alpha s_0+\beta s_1$. For the non-linear Niederreiter--Robinson (NR) mapping over prime $\F_p$, we derive the exact slope spectrum: $(p-3)/2$ uniform slopes, $(p-1)/2$ two-to-one slopes, and two boundary slopes collapsing $(p+1)/2$ masks onto~$0$. We prove a universal worst-slope lower bound $\max_v\Pr[Y_{k^\ast}=v]\ge 2/n$ ($H_\infty(Y_{k^\ast})\le\log_2(n/2)$) over any field of size~$n\ge2$, and connect non-uniform slopes over prime $\F_p$ to directions determined by $\mathcal{G}_\theta\subset\mathrm{AG}(2,p)$: by R\'edei's theorem $(p-3)/2$ uniform slopes is the global optimum among non-affine maps, by the Lov\'asz--Schrijver theorem the NR family (up to affine equivalence) is the unique extremal attaining it (forcing the two boundary slopes), and every complete mapping of $\F_p$ ($p\ge3$) has some slope of maximum probability at least $3/p$.
\end{abstract}


\section{Introduction}

Higher-order masking schemes protect cryptographic implementations against physical side-channel leakage, where register transitions, glitches, and share coupling violate the idealized $t$-probing model~\cite{IshaiSahaiWagner2003,MangardPoppGammel2005,NikovaRechbergerRijmen2006,BalaschEtAl2014Lazy,PapagiannopoulosVeshchikov2017,FaustEtAl2018,CassiersStandaert2021}. A natural algebraic candidate for $2$-share masking over a finite abelian group $(G,+)$ is the encoding $E_\theta(x;r)=(x-r,\;x+\theta(r))$ with $\theta$ a \emph{complete mapping}~\cite{HallPaige1955,NiederreiterRobinson1982}, so that $(s_0,s_1)$ forms a pair of orthogonal Latin squares~\cite{Evans2018}.

Rather than proposing this encoding as an unvalidated engineering replacement for existing schemes, this paper provides a complete mathematical map of what complete-mapping encodings can and cannot achieve:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Group characterization and IPM collapse (Sec.~\ref{sec:cmols}).} Marginal uniformity, difference uniformity, and sum uniformity characterize \emph{strong} complete mappings (Thm.~\ref{thm:char}). However, for linear $\theta(r)=cr$ over a field, $E_\theta$ is literally a share-swapped $2$-share inner-product masking (IPM) encoding~\cite{BalaschEtAl2012IPM,BalaschEtAl2015IPM} of $(c+1)x$ (Prop.~\ref{prop:ipm}). Every field-linear instantiation $\theta(r)=cr$ of CM-OLS therefore collapses to IPM (maps that are merely $\F_2$-linear, such as $\theta_5$ below, are not of this form).
  \item \textbf{Exact correspondence and separation with leakage squeezing (Sec.~\ref{sec:ls}).} Over $\F_2^n$, $E_\theta$ is leakage squeezing~\cite{MaghrebiGuilleyDanger2011,CarletEtAl2014Squeezing} with $F=\eta_+=\theta\oplus\id$ read through the involution $\Phi(a,b)=(a,a\oplus b)$ (Prop.~\ref{prop:twin}). Every complete mapping equalizes same-index bit pairs ($\mathbb{E}[s_{0,i}\land s_{1,i}]=1/4$, Thm.~\ref{thm:andglitch}), and the distribution of $\HD(s_0,s_1)=\HW(\eta_+(r))$ is $x$-independent at every order; conversely, leakage squeezing achieves $\HD$-distribution immunity \emph{iff} $F$ is an orthomorphism (Thm.~\ref{thm:lsorder}). Over $\F_2^8$, an exact rational Delsarte LP certificate proves $d(\theta)\le5$ (security order at most $4$) for every complete mapping, whereas Nordstrom--Robinson leakage squeezing~\cite{NordstromRobinson1967,HammonsEtAl1994,MaghrebiEtAl2012Optimal} attains $d=6$ (security order $5$), and every leakage-squeezing bijection with $d\ge6$ pays with a deterministic $\HD$ parity leak (Thm.~\ref{thm:ls8}). Exact Farkas/LP bounds also settle optimal field multipliers over $\F_{2^4}$ and $\F_{2^6}$.
  \item \textbf{Linear coupling probes, worst-slope bounds, and finite-geometry rigidity (Sec.~\ref{sec:linear}).} Non-linear maps avoid deterministic linear decoders (Prop.~\ref{prop:nogo}), yet for every map $\theta$ over $\F_n$ ($n\ge2$) some slope $k^\ast$ has a collision concentration $\max_v\Pr[\theta(R)-k^\ast R=v]\ge 2/n$ (Thm.~\ref{thm:worst}). Over prime $\F_p$, we determine the exact slope spectrum of the Niederreiter--Robinson mapping (Thm.~\ref{thm:nr}) and identify non-bijective slopes with directions determined by the graph $\mathcal{G}_\theta\subset\mathrm{AG}(2,p)$ (Thm.~\ref{thm:directions}). R\'edei's theorem~\cite{Redei1973} proves that $(p-3)/2$ uniform slopes is the global optimum among non-affine maps, Lov\'asz--Schrijver~\cite{LovaszSchrijver1981} proves the NR family (up to affine equivalence) is the unique extremal attaining it (necessarily inheriting two $(p+1)/2$-to-$1$ boundary slopes), and a pigeonhole bound proves $\max_{k,v}\Pr[Y_k=v]\ge3/p$ for every complete mapping of $\F_p$.
\end{enumerate}

\section{Preliminaries}
\label{sec:prelim}

Let $(G,+)$ be a finite abelian group.

\begin{definition}[Complete and strong complete mappings]
A bijection $\theta\colon G\to G$ is a \emph{complete mapping} if $\eta_+(y)\coloneqq y+\theta(y)$ is bijective (equivalently, $\eta_+$ is an \emph{orthomorphism}). It is \emph{strong} if $\eta_-(y)\coloneqq\theta(y)-y$ is also bijective.
\end{definition}

\noindent\textbf{Existence.} By the Hall--Paige theorem~\cite{HallPaige1955,Wilcox2009,Evans2009Sporadic,BrayEtAl2020HallPaige,Evans2018}, a finite group admits a complete mapping iff its Sylow $2$-subgroup is trivial or non-cyclic. Thus $\F_2^k$ ($k\ge2$) and $\mathbb{Z}_q$ ($q$ odd) admit complete mappings, whereas cyclic $2$-groups $\mathbb{Z}_{2^k}$ ($k\ge1$) never do.

\begin{remark}[Canonical instantiations]\label{rem:inst}
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Linear over $\F_q$ ($q$ odd).} $\theta(r)=cr$: $\eta_\pm(r)=(c\pm1)r$, strong iff $c\notin\{0,\pm1\}$.
  \item \textbf{Niederreiter--Robinson (NR) over $\F_q$, $q$ odd.} (This NR is unrelated to the Nordstrom--Robinson code, abbreviated NoR below.) With $\chi$ the quadratic character, $\theta_c(r)=r^{(q+1)/2}+cr=r(\chi(r)+c)$ is a complete mapping iff $c^2-1$ and $c^2+2c$ are nonzero squares~\cite{NiederreiterRobinson1982}, and strong iff $c^2-2c$ is also a nonzero square (e.g., $c=16$ for $q=3329$).
  \item \textbf{Feistel-inversion over $\F_2^8$.} With $r=(u,v)\in\F_{2^4}^2$, $u_1=u\oplus v^{-1}$, $v_1=v\oplus u_1^{-1}$ ($0^{-1}=0$), $\theta(r)=(u_1,v_1)$ and $\eta_+(r)=(v^{-1},u_1^{-1})$ are bijective.
\end{itemize}
\end{remark}

\noindent\textbf{Leakage abstractions.} We analyze encodings both under bit-level multilinear leakage functions $\ell\colon\F_2^{2n}\to\mathbb{R}$ (which cover Hamming weights $\HW$, Hamming distances $\HD$, and $\mathsf{AND}$-glitch products $s_{0,i}\land s_{1,i}$) and under the algebraic \emph{linear-coupling abstraction} $\mathcal{M}^{\mathrm{lin}}$, where an adversary observes $\alpha s_0+\beta s_1$ for chosen $(\alpha,\beta)\ne(0,0)$ in $\F$.

\section{Algebraic Characterization and IPM Equivalence}
\label{sec:cmols}

\begin{construction}[$2$-share CM-OLS]
For $x\in G$ and uniform $r\in G$: $E_\theta(x;r)=(s_0,s_1)=(x-r,\;x+\theta(r))$ and $\Dec_\theta(s_0,s_1)=s_0+\eta_+^{-1}(s_1-s_0)$.
\end{construction}

\begin{theorem}[Uniformity characterization]\label{thm:char}
Let $E_\theta(x;r)=(x-r,\;x+\theta(r))$ on $(G,+)$.
\begin{enumerate}[leftmargin=1.5em]
  \item For every $x$, both marginals $s_0,s_1$ are uniform iff $\theta$ is bijective.
  \item $s_1-s_0$ is uniform iff $\eta_+$ is bijective; its distribution never depends on $x$. If $G=\F_2^k$, then $s_1-s_0=s_0\oplus s_1$ and the distribution of $\HD(s_0,s_1)=\HW(s_0\oplus s_1)$ is independent of $x$, at every order, for \emph{every} $\theta$.
  \item $s_0+s_1$ is uniform and independent of $x$ iff $\eta_-$ is bijective (for every finite abelian $G$; if $G=\F_2^k$ then $\eta_-=\eta_+$ and $s_0+s_1=s_0\oplus s_1$).
\end{enumerate}
Hence all three uniformity properties hold simultaneously iff $\theta$ is a strong complete mapping.
\end{theorem}

\begin{proof}
(1) For fixed $x$, $r\mapsto x-r$ is bijective, and $r\mapsto x+\theta(r)$ is uniform iff $\theta$ is balanced, i.e., bijective on the finite set $G$.
(2) $s_1-s_0=r+\theta(r)=\eta_+(r)$ does not involve $x$, and is uniform iff $\eta_+$ is bijective.
(3) $s_0+s_1=2x+\eta_-(r)$ is a translate of $\eta_-(r)$ by the fixed element $2x$, so it is uniform iff $\eta_-(r)$ is, i.e., iff $\eta_-$ is bijective; this does not require $2$ to be invertible in $G$, and uniformity for every $x$ gives independence of $x$.
\end{proof}

\begin{proposition}[Linear CM-OLS is share-swapped IPM]\label{prop:ipm}
Let $\F$ be a field, $c\notin\{0,-1\}$, and $\theta(r)=cr$. For each $x$, $(s_0,s_1)=E_\theta(x;r)$ is uniform on $\{(a,b):ca+b=(c+1)x\}$. Equivalently, $(s_1,s_0)$ is distributed as a $2$-share IPM encoding~\cite{BalaschEtAl2012IPM} with $\mathbf{l}=(1,c)$ of the rescaled secret $(c+1)x$.
\end{proposition}

\begin{proof}
$cs_0+s_1=c(x-r)+x+cr=(c+1)x$, and $r\mapsto(x-r,x+cr)$ maps bijectively onto the $|\F|$-point line $\{ca+b=(c+1)x\}$.
\end{proof}

\begin{theorem}[Bit-pair uniformity over $\F_2^k$]\label{thm:andglitch}
Let $G=\F_2^k$, $k\ge2$, $\theta$ a complete mapping. For every $x$ and bit index $i$:
(1) $(s_{0,i},s_{1,i})$ is uniform on $\{0,1\}^2$, hence $\mathbb{E}_r[s_{0,i}\land s_{1,i}]=\tfrac14$ (versus $\tfrac12(1-x_i)$ for $(r,x\oplus r)$);
(2) for every $u\ne0$, $\langle u,s_0\oplus s_1\rangle$ is balanced.
\end{theorem}

\begin{proof}
With $\varepsilon_a=(-1)^a$, the joint distribution of $(s_{0,i},s_{1,i})$ is determined by $\mathbb{E}[\varepsilon_{s_{0,i}}]$, $\mathbb{E}[\varepsilon_{s_{1,i}}]$, and $\mathbb{E}[\varepsilon_{s_{0,i}\oplus s_{1,i}}]$, which equal $\pm\mathbb{E}[\varepsilon_{r_i}]$, $\pm\mathbb{E}[\varepsilon_{\theta(r)_i}]$, and $\mathbb{E}[\varepsilon_{\eta_+(r)_i}]$; all three vanish because $\id,\theta,\eta_+$ are bijections. Likewise $s_0\oplus s_1=\eta_+(r)$.
\end{proof}

\section{Equivalence and Separation with Leakage Squeezing}
\label{sec:ls}

Leakage squeezing (LS)~\cite{MaghrebiGuilleyDanger2011,CarletEtAl2014Squeezing} encodes $x\in\F_2^n$ as $(x\oplus r,\;F(r))$ for a bijection $F$ of $\F_2^n$. For a map $f$ of $\F_2^n$, let $\mathcal{G}_f=\{(r,f(r))\}\subset\F_2^{2n}$, $W_f(a,b)=\sum_r(-1)^{\langle a,r\rangle\oplus\langle b,f(r)\rangle}$, and let $d(f)=\min\{\mathrm{wt}(a)+\mathrm{wt}(b):(a,b)\ne0,\,W_f(a,b)\ne0\}$ be the dual distance of $\mathcal{G}_f$.

\begin{proposition}[Twin encodings]\label{prop:twin}
Let $\Phi(a,b)=(a,a\oplus b)$ on $\F_2^{2n}$.
(1) For any complete mapping $\theta$, $E_\theta(x;r)=\Phi(x\oplus r,\;\eta_+(r))$.
(2) Conversely, LS with a bijection $F$ is $\Phi$ applied to CM-OLS with $\theta=F\oplus\id$ iff $F$ is an orthomorphism.
(3) $W_{\eta_+}(a,b)=W_\theta(a\oplus b,\,b)$.
\end{proposition}

\begin{proof}
$(x\oplus r)\oplus\eta_+(r)=x\oplus\theta(r)$, and $\langle a,r\rangle\oplus\langle b,r\oplus\theta(r)\rangle=\langle a\oplus b,r\rangle\oplus\langle b,\theta(r)\rangle$.
\end{proof}

Because $\Phi$ rotates the stored register basis, it changes $d$: for the optimal linear map $\theta_5$ below, $d(\theta_5)=5$ whereas $d(\eta_+)=3$.

\begin{theorem}[Bit-level comparison]\label{thm:lsorder}
Let $\ell\colon\F_2^{2n}\to\mathbb{R}$ be any multilinear leakage function of the $2n$ stored bits.
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{CM-OLS.} If $\deg\ell<d(\theta)$, then $\mathbb{E}_r[\ell(E_\theta(x;r))]$ is independent of $x$. Any function of $s_0\oplus s_1$ (in particular $\HD(s_0,s_1)$) has $x$-independent distribution at all orders, whatever $d(\theta)$ is.
  \item \textbf{LS.} If $\deg\ell<d(F)$, then $\mathbb{E}_r[\ell(x\oplus r,F(r))]$ is independent of $x$. The distribution of $\HD(s_0,s_1)$ is $x$-independent iff $F$ is an orthomorphism.
  \item \textbf{Tightness.} If $\mathrm{wt}(a)+\mathrm{wt}(b)=d$ and $W\ne0$ at a revealing character ($a\ne b$ for CM-OLS; $a\ne0$ for LS), $\chi_{a,b}$ has degree $d$ and $x$-dependent mean $(-1)^{\langle a\oplus b,x\rangle}W_\theta(a,b)/2^n$ (CM-OLS) or $(-1)^{\langle a,x\rangle}W_F(a,b)/2^n$ (LS).
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $\ell$ in characters $\chi_{a,b}$ yields (3) and the degree-$d$ bounds of (1)--(2): for CM-OLS the $x$-factor of $\chi_{a,b}$ is trivial exactly when $a=b$, and then $W_\theta(a,a)=\sum_r(-1)^{\langle a,\eta_+(r)\rangle}=0$ for $a\ne0$; for LS it is trivial exactly when $a=0$, and $W_F(0,b)=0$ for $b\ne0$. Hence an $x$-dependent term must have $W\ne0$ and weight $\ge d$. For CM-OLS, $s_0\oplus s_1=\eta_+(r)$ does not involve $x$. For LS, $\HD=\HW(x\oplus g(r))$ with $g=F\oplus\id$ has law $\Pr[\HD=w]=2^{-n}\sum_jK_w(j)\sum_{\mathrm{wt}(u)=j}\hat\mu(u)(-1)^{\langle u,x\rangle}$, where $\mu$ is the law of $g(R)$. Since the Krawtchouk matrix satisfies $K^2=2^nI$ (linearly independent columns) and distinct characters of $x$ are linearly independent, this law is $x$-independent iff $\hat\mu(u)=0$ for all $u\ne0$, i.e., iff $g$ is bijective.
\end{proof}

\noindent\textbf{Convention.} By Theorem~\ref{thm:lsorder}, a graph code of dual distance $d$ gives \emph{security order} $d-1$~\cite{ChengEtAl2021}: every leakage function of degree at most $d-1$ has an $x$-independent mean.

\begin{theorem}[Order separation over $\F_2^8$]\label{thm:ls8}
Every complete mapping $\theta$ of $\F_2^8$ satisfies $d(\theta)\le5$ (security order at most $4$). For LS, the Nordstrom--Robinson (NoR) bijection $F_{\mathrm{NoR}}$ (Gray image of the $\mathbb{Z}_4$ octacode~\cite{NordstromRobinson1967,HammonsEtAl1994,MaghrebiEtAl2012Optimal}, systematic on its first $8$ coordinates) has $d(F_{\mathrm{NoR}})=6$ (security order $5$). Moreover, every map $f$ of $\F_2^8$ with $d(f)\ge6$ satisfies $|W_f(\mathtt{FF},\mathtt{FF})|=256$, forcing $\HD(s_0,s_1)\equiv\mathrm{wt}(x)+c\pmod2$ in LS.
\end{theorem}

\begin{proof}
Let $B_w=2^{-16}\sum_{\mathrm{wt}(a,b)=w}W_f(a,b)^2$ be the dual distance distribution of $\mathcal{G}_f$ ($|\mathcal{G}_f|=256$). By Parseval, $\sum_wB_w=256$ with $B_0=1$, and the MacWilliams transform $A_i=2^{-8}\sum_wB_wK_i(w)\ge0$ (length $16$) is the distance distribution~\cite{Delsarte1973}. Assume $B_1=\dots=B_5=0$, so $K_i(0)+\sum_{j\ge6}K_i(j)B_j\ge0$ for all $i$ and $\sum_{j\ge6}B_j=255$. Take the exact rational multipliers $y_1=\tfrac{3}{128}$, $y_2=\tfrac{1}{120}$, $y_3=\tfrac{9}{2240}$, $y_4=\tfrac{11}{8960}$, $y_{12}=\tfrac{3}{8960}$, $y_{13}=\tfrac{3}{4480}$, $y_{14}=\tfrac{1}{960}$ (all others $0$) and $z=\tfrac1{32}$. Exact arithmetic confirms $\sum_iy_iK_i(j)+z\le[j=16]$ for $j=6,\dots,16$ and $-\sum_iy_iK_i(0)+255z=1$. With $B_j\ge0$ and $A_i\ge0$ this gives
\[ B_{16}\ \ge\ \sum_{j\ge6}\Big(\sum_iy_iK_i(j)+z\Big)B_j\ \ge\ -\sum_iy_iK_i(0)+255z\ =\ 1. \]
Since $B_{16}=W_f(\mathtt{FF},\mathtt{FF})^2/2^{16}\le1$, we get $B_{16}=1$ and $|W_f(\mathtt{FF},\mathtt{FF})|=256$. Moreover, at $B_{16}=1$ complementary slackness ($A_i=0$ for $y_i>0$ and $B_{11}=B_{12}=B_{13}=0$ from strict inequality) together with $\sum_{j\ge6}B_j=255$ gives an $8\times7$ rational system in $(B_6,B_7,B_8,B_9,B_{10},B_{14},B_{15})$ of full rank~$7$ whose unique solution sets $(B_6,B_8,B_{10},B_{16})=(112,30,112,1)$ and $B_7=B_9=B_{14}=B_{15}=0$, the Nordstrom--Robinson distribution. For any complete mapping, $W_\theta(\mathtt{FF},\mathtt{FF})=\sum_r(-1)^{\mathrm{wt}(\eta_+(r))}=0$ because $\eta_+$ is bijective, so $d(\theta)\ge6$ is impossible. For LS, $(-1)^{\HD}=\chi_{\mathtt{FF},\mathtt{FF}}$ has mean $(-1)^{\mathrm{wt}(x)}W_F(\mathtt{FF},\mathtt{FF})/256=\pm(-1)^{\mathrm{wt}(x)}$, which is the stated parity relation. Enumeration confirms $F_{\mathrm{NoR}}$ is a bijection with $d=6$ and not an orthomorphism. No permutation of the $16$ coordinates can turn it into one: an orthomorphism $F$ with $d(F)=6$ would give $|W_F(\mathtt{FF},\mathtt{FF})|=256$, so $\mathrm{wt}(r)+\mathrm{wt}(F(r))$ would have constant parity, whereas bijectivity of $F\oplus\id$ forces $\sum_r(-1)^{\mathrm{wt}(r\oplus F(r))}=0$.
\end{proof}

Linear hill-climbing finds the complete mapping $\theta_5$ with
\[ \theta_5(e_0,\dots,e_7)=(\mathtt{DE},\mathtt{B8},\mathtt{8B},\mathtt{BF},\mathtt{E9},\mathtt{A5},\mathtt{D3},\mathtt{7D}) \]
reaching $d(\theta_5)=5$ (and linear LS $F_5$ with $d=5$); piecewise-affine simulated annealing up to $16$ pieces did not find a non-linear complete mapping with $d=5$ and $|W|<256$. Tables~\ref{tab:ls}--\ref{tab:mi} quantify the resulting trade-off across exact noise-free moments (including $\gamma=2$ in $\F_{2^8}=\F_2[z]/(z^8+z^4+z^3+z+1)$ and the retired Feistel map with $d=2$, security order $1$) and numerical mutual information. Here $F_{\mathrm{NoR}}$ is obtained from the octacode with systematic generator $(I_4\mid A)$, rows $3121,1231,3332,2311$, under the Gray map $0,1,2,3\mapsto00,01,11,10$; if generated instead by cyclic shifts of $(3,1,2,1,0,0,0)$ with an appended parity symbol, the simulator-$L$ value at $\sigma=1$ is $4.2\cdot10^{-3}$ instead of $4.5\cdot10^{-3}$, slightly below $\theta_5$.

\begin{table}[t]
  \centering
  \caption{Exact (noise-free, all $2^{16}$ pairs $(x,r)$) head-to-head over $\F_2^8$. $d$: dual distance of the stored graph code (Thm.~\ref{thm:lsorder}). $|W|$@$d$: largest normalized Walsh value among revealing characters of weight $d$. TV$_{\HD}$: $\max_x$ total-variation distance between the law of $\HD(s_0,s_1)$ given $x$ and its average. $\Delta\mu_k$: $\max_x-\min_x$ of the $k$-th central moment of the leakage function $L=\HW(s_0)+\HW(s_1)+0.8\HD+0.4\HW(s_0\land s_1)$ (the first moment is flat for every row except plain Boolean, where $\Delta\mu_1=4.8$). $|t_2|$: median over $5$ seeds of the second-order (centered-squared) Welch statistic with $\mathcal{N}(0,1.5^2)$ noise, $N=10^4$ per class, at the $x$ with the largest exact variance deviation.}
  \label{tab:ls}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}llcccccr@{}}
    \toprule
    \textbf{Family} & \textbf{Map} & $d$ & $|W|$@$d$ & TV$_{\HD}$ & $\Delta\mu_2$ & $\Delta\mu_3$ & $|t_2|$ \\
    \midrule
    Plain Boolean & $F=\id$ & 2 & 1.00 & 0.996 & 11.52 & 0.00 & 51.4 \\
    LS & $F=\eta_+$ of Feistel & 2 & 0.25 & 0 & 2.70 & 18.83 & 7.9 \\
    LS & linear $F_5$ & 5 & 1.00 & 0.043 & 0 & 0.97 & 0.5 \\
    LS & Nordstrom--Robinson & 6 & 0.50 & 0.508 & 0 & 0 & 0.5 \\
    \midrule
    CM-OLS & Feistel (Rem.~\ref{rem:inst}) & 2 & 0.0625 & 0 & 1.80 & 13.93 & 6.7 \\
    CM-OLS & linear, $\gamma=2$ in $\F_{2^8}$ & 2 & 1.00 & 0 & 7.92 & 27.86 & 17.5 \\
    CM-OLS & linear $\theta_5$ & 5 & 1.00 & 0 & 0 & 0.65 & 0.8 \\
    \bottomrule
  \end{tabular}
\end{table}

\noindent\textbf{Reading of Table~\ref{tab:ls}.} The Feistel map and linear CM-OLS with $\gamma=2$ have $d=2$: their first moment is flat but their variance depends on $x$, so a second-order test fails at $N=10^4$. Among $\HD$-immune encodings the linear $\theta_5$ is the best we found ($d=5$, first two moments of $L$ flat). Nordstrom--Robinson LS has the higher order ($d=6$) but leaks $\mathrm{wt}(x)\bmod 2$ through the share distance (TV$=0.508$). The vanishing $\Delta\mu_3$ of Nordstrom--Robinson is an observation of the exact computation, not a consequence of $d=6$: $d=6$ guarantees flat means only for leakage of degree at most $5$, whereas $L^3$ has degree $6$.

\begin{table}[t]
  \centering
  \caption{Mutual information (bits) $I(x;\ell(s_0,s_1)+\mathcal{N}(0,\sigma^2))$ on $\F_2^8$, computed from the exact conditional laws by $6{,}000$-point numerical integration.}
  \label{tab:mi}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}llrrrr@{}}
    \toprule
    \textbf{Model} & \textbf{Encoding} & $\sigma=0.25$ & $\sigma=1$ & $\sigma=2$ & $\sigma=4$ \\
    \midrule
    $\HD$ only & CM-OLS $\theta_5$ / Feistel & $0$ & $0$ & $0$ & $0$ \\
     & LS Nordstrom--Robinson & $8.5\cdot10^{-1}$ & $4.6\cdot10^{-3}$ & $1.2\cdot10^{-4}$ & $1.3\cdot10^{-6}$ \\
    \midrule
    bit-weighted & CM-OLS $\theta_5$ & $2.0\cdot10^{-2}$ & $2.3\cdot10^{-3}$ & $1.2\cdot10^{-4}$ & $8.7\cdot10^{-7}$ \\
     & LS Nordstrom--Robinson & $7.0\cdot10^{-1}$ & $2.6\cdot10^{-3}$ & $7.4\cdot10^{-5}$ & $2.7\cdot10^{-7}$ \\
     & CM-OLS Feistel & $2.7\cdot10^{-2}$ & $4.1\cdot10^{-3}$ & $5.1\cdot10^{-4}$ & $2.4\cdot10^{-5}$ \\
    \midrule
    simulator $L$ & CM-OLS $\theta_5$ & $3.1\cdot10^{-2}$ & $4.3\cdot10^{-3}$ & $4.9\cdot10^{-4}$ & $1.4\cdot10^{-5}$ \\
     & LS Nordstrom--Robinson & $3.2\cdot10^{-1}$ & $4.5\cdot10^{-3}$ & $4.1\cdot10^{-4}$ & $7.7\cdot10^{-6}$ \\
     & CM-OLS Feistel & $4.0\cdot10^{-2}$ & $7.1\cdot10^{-3}$ & $1.6\cdot10^{-3}$ & $1.8\cdot10^{-4}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{remark}[Short-width complete mappings over $\F_{2^4}$ and $\F_{2^6}$]\label{rem:cbdgamma}
Applying Thm.~\ref{thm:lsorder} to linear multipliers $\theta(r)=\gamma r$ over $\F_{2^n}$ ($n\in\{4,6\}$, relevant to $2\eta$-bit binomial sampling) across every irreducible polynomial shows: (a) $\gamma=2$ always gives $d=2$: for shares $(b_0,b_1)=(b\oplus r,\;b\oplus\gamma r)$ of a secret $b$, multiplication by $z$ yields the deterministic two-wire relations $b_{0,i}\oplus b_{1,i+1}=b_i\oplus b_{i+1}$ for $i=1,\dots,n-1$ with indices taken mod $n$ (the case $i=n-1$ is the wrap-around relation $b_{0,n-1}\oplus b_{1,0}=b_{n-1}\oplus b_0$), i.e., $n-1$ of them, three for $n=4$ and five for $n=6$ (modulus $z^n+z+1$); (b) optimal field multipliers attain $d=3$ for $n=4$ ($\gamma=3$, $z^4+z+1$) and $d=4$ for $n=6$ ($\gamma=7$, $z^6+z+1$); (c) both are optimal among \emph{all} complete mappings: for $n=6$, the exact integer Farkas certificate $y_1=y_{12}=8$, $y_2=y_{11}=3$, $y_3=y_{10}=1$, $z=16$ rules out $d\ge5$ for any $(12,64)$ code ($0\ge384$); for $n=4$, $y_1=\tfrac18$, $y_2=\tfrac{11}{224}$, $y_6=\tfrac{3}{224}$, $z=\tfrac14$ forces $B_8=1$ at $d=4$, which complete mappings exclude.
\end{remark}

\section{Linear Coupling Probes, Worst-Slope Bounds, and Finite-Geometry Directions}
\label{sec:linear}

\begin{proposition}[Linear no-go, restated]\label{prop:nogo}
Let $(s_0,s_1)=(a_0x+b_0r,\;a_1x+b_1r)$ over a field with $(b_0,b_1)\ne(0,0)$ and $\Delta=a_0b_1-a_1b_0\ne0$. Then $b_1s_0-b_0s_1=\Delta x$ is, up to scaling, the unique $r$-independent linear functional.
\end{proposition}

\begin{proof}
$b_1(a_0x+b_0r)-b_0(a_1x+b_1r)=\Delta x$, and $\alpha s_0+\beta s_1$ cancels $r$ iff $\alpha b_0+\beta b_1=0$.
\end{proof}

For $E_\theta$ and $\beta\ne0$, setting $k=\alpha/\beta$ gives $\alpha s_0+\beta s_1=(\alpha+\beta)x+\beta\,Y_k$, where $Y_k\coloneqq\theta(r)-kr$.

\begin{theorem}[Exact slope spectrum of the NR mapping]\label{thm:nr}
Let $q$ be an odd prime and $\theta_c(r)=r^{(q+1)/2}+cr$ a strong complete mapping ($c\notin\{0,\pm1,\pm2\}$). Then:
(1) for $k\notin\{c-1,c+1\}$, $Y_k$ is uniform iff $(c-k)^2-1$ is a nonzero square, and $2$-to-$1$ on $(q-1)/2$ nonzero values otherwise ($\max_v\Pr[Y_k=v]\le2/q$, $H_\infty\ge\log_2(q/2)$);
(2) for $k\in\{c-1,c+1\}$, one coset plus $0$ collapses to $0$ ($\max_v\Pr[Y_k=v]=\frac{q+1}{2q}$, $H_\infty\approx1$ bit);
(3) exactly $(q-3)/2$ slopes are uniform, $(q-1)/2$ are $2$-to-$1$, and $2$ are boundary slopes ($1663$ uniform, $1664$ two-to-one, and $2$ boundary slopes for $q=3329$, $c=16$, with boundary Shannon entropy $\approx6.3486$ bits).
\end{theorem}

\begin{proof}
Let $Q^\pm$ be the quadratic residues and non-residues. $Y_k(r)$ equals $(c-k+1)r$ on $Q^+$, $(c-k-1)r$ on $Q^-$, and $Y_k(0)=0$. Put $a=c-k+1$, $a'=c-k-1$; they differ by $2\ne0$, so they are not both zero.
(1) For $k\notin\{c\pm1\}$ both are nonzero, so $Y_k$ is injective on each coset, takes only nonzero values there, and takes the value $0$ only at $r=0$. The image of $aQ^+$ is the class of $a$. The image of $a'Q^-$ is the class \emph{opposite} to that of $a'$ (the class of $\nu a'$ for a non-residue $\nu$; for $q\equiv1\pmod4$, e.g., $q=3329$, this is \emph{not} the class of $-a'$, since $\chi(-1)=1$). The two images are therefore disjoint iff $\chi(a)=\chi(a')$, i.e., iff $\chi(aa')=1$, where $aa'=(c-k)^2-1$; otherwise both images are the same class and each of its points has exactly two preimages.
(2) For $k=c+1$: $a=0$, so $Q^+\cup\{0\}\mapsto0$ and $Q^-\mapsto-2r$ injectively; $k=c-1$ is symmetric.
(3) With $t=c-k$, $k\notin\{c\pm1\}$ means $t\ne\pm1$. Since $\sum_{t\in\F_q}\chi(t^2-1)=-1$~\cite[Thm.~5.48]{LidlNiederreiter1997} and $t=\pm1$ contribute $0$, the numbers $n_\pm$ of $t$ with $\chi(t^2-1)=\pm1$ satisfy $n_+-n_-=-1$ and $n_++n_-=q-2$, so $n_+=(q-3)/2$ and $n_-=(q-1)/2$. The Shannon value follows from the distribution in (2).
\end{proof}

\begin{theorem}[Worst-slope bound]\label{thm:worst}
For any $\theta\colon\F\to\F$ on $|\F|=n\ge2$, let $N_k=|\{(r_1,r_2):r_1\ne r_2,\;\theta(r_1)-kr_1=\theta(r_2)-kr_2\}|$. Then $\sum_{k\in\F}N_k=n(n-1)$ and $\mathrm{CP}(Y_k)=(n+N_k)/n^2$, so some $k^\ast$ satisfies
\[
  \max_v\Pr[Y_{k^\ast}=v]\;\ge\;\frac{2}{n},\qquad
  H_\infty(Y_{k^\ast})\;\le\;\log_2\frac{n}{2}.
\]
If $m<n$ slopes have $N_k=0$, some slope has $\mathrm{CP}(Y_k)\ge\frac1n+\frac{n-1}{n(n-m)}$. By contrast, $\theta(r)=r^2$ ($n$ odd) achieves $2/n$ on every slope, and $r^{-1}$ achieves $\le3/n$ for $k\ne0$.
\end{theorem}

\begin{proof}
Each ordered pair $r_1\ne r_2$ determines a unique slope $k=(\theta(r_2)-\theta(r_1))/(r_2-r_1)$, so $\sum_k N_k=n(n-1)$. Writing $c_v=|\{r:Y_k(r)=v\}|$, we have $\sum_v c_v=n$ and $N_k=\sum_v c_v(c_v-1)$, whence $\mathrm{CP}(Y_k)=\sum_v(c_v/n)^2=(n+N_k)/n^2\le\max_v\Pr[Y_k=v]$. Picking any $r_1\ne r_2$ and setting $k^\ast=(\theta(r_2)-\theta(r_1))/(r_2-r_1)$ collapses $r_1,r_2$ to the same image, giving $\max_v c_v\ge2$ and $\max_v\Pr[Y_{k^\ast}=v]\ge2/n$. The $m$ slopes with $N_k=0$ contribute nothing, so the remaining $n-m$ slopes carry $n(n-1)$ pairs and some slope has $N_k\ge n(n-1)/(n-m)$, which gives the stated $\mathrm{CP}$ bound. Finally, $r^2-kr=(r-k/2)^2-k^2/4$ is at most $2$-to-$1$; for $r^{-1}$ ($k\ne0$), $r_1^{-1}-kr_1=r_2^{-1}-kr_2$ with $r_1r_2\ne0$ gives $r_1r_2=-1/k$, so each nonzero $r_1$ has at most one partner, giving at most $3$ preimages including $r=0$.
\end{proof}

\begin{corollary}[Specialization to $q=3329$]\label{cor:q}
Every $\theta$ on $\F_{3329}$ has some linear probe with $H_\infty\le\log_2(q/2)\approx10.7009$ bits. For every \emph{complete} mapping, Thm.~\ref{thm:directions}(4) sharpens this to $H_\infty\le\log_2(q/3)\approx10.1159$ bits; NR achieves $\ge\log_2(q/2)$ on $3327$ of $3329$ slopes, with $(q^2-1)/4$ ordered colliding pairs on each of its two boundary slopes. Together these use about half of the total budget $q(q-1)$ of Thm.~\ref{thm:worst}, and the other half is spread as $q-1$ pairs on each of $(q-1)/2$ slopes.
\end{corollary}

\begin{theorem}[Finite-geometry directions and uniqueness of NR]\label{thm:directions}
Let $p$ be an odd prime and $\theta\colon\F_p\to\F_p$ with graph $\mathcal{G}_\theta=\{(r,\theta(r)):r\in\F_p\}\subset\mathrm{AG}(2,p)$ and determined directions $D(\mathcal{G}_\theta)=\{(\theta(r_2)-\theta(r_1))/(r_2-r_1):r_1\ne r_2\}\subseteq\F_p$.
\begin{enumerate}[leftmargin=1.5em]
  \item $k\in\F_p$ makes $Y_k$ uniform iff $k\notin D(\mathcal{G}_\theta)$, so the number of uniform slopes is $p-|D(\mathcal{G}_\theta)|$.
  \item If $\theta$ is affine, $|D(\mathcal{G}_\theta)|=1$; if $\theta$ is non-affine, R\'edei's theorem\footnote{The bound $(p+3)/2$ is commonly attributed to R\'edei and Megyesi; the reference given here is R\'edei's treatise.}~\cite{Redei1973} gives $|D(\mathcal{G}_\theta)|\ge(p+3)/2$, so at most $(p-3)/2$ slopes are uniform.
  \item By Lov\'asz--Schrijver~\cite{LovaszSchrijver1981}, a non-affine $\theta$ achieves $(p-3)/2$ uniform slopes iff $\mathcal{G}_\theta$ is affinely equivalent in $\mathrm{AG}(2,p)$ to $\{(x,x^{(p+1)/2})\}$, i.e., iff $\theta(r)=\alpha(r-r_0)^{(p+1)/2}+\beta r+\gamma$ ($\alpha\ne0$). Every such map therefore inherits two $(p+1)/2$-to-$1$ boundary slopes ($k=\beta\pm\alpha$).
  \item Every complete mapping of $\F_p$ satisfies $\max_{k,v}\Pr[Y_k=v]\ge3/p$; more generally, $\max_{k,v}\Pr[Y_k=v]\le M/p$ forces at least $(p-1)/(M-1)$ non-uniform slopes.
\end{enumerate}
\end{theorem}

\begin{proof}
\noindent\emph{Parts (1)--(2).} For $r_1\ne r_2$, the equality $Y_k(r_1)=Y_k(r_2)$ holds exactly when $k=(\theta(r_2)-\theta(r_1))/(r_2-r_1)$. Thus $Y_k$ is uniform precisely when $k$ is not a determined direction. Since $\theta$ is a function, its graph determines no vertical direction; R\'edei's theorem then gives the stated lower bound over prime $\F_p$.

\smallskip\noindent\emph{Part (3).} By Lov\'asz--Schrijver, an extremal graph is an affine image of $\{(x,f(x)):x\in\F_p\}$, where $f(x)=x^{(p+1)/2}=x\chi(x)$. Write this image as $(u(x),v(x))=(ax+bf(x)+e_1,\;cx+df(x)+e_2)$ with $ad-bc\ne0$. For it to be the graph of a function $v=\theta(u)$, the map $u(x)-e_1=x(a+b\chi(x))$ must be a bijection.

If $b=0$, then $a\ne0$ and inverting $u$ gives $\theta(u)=\alpha(u-e_1)^{(p+1)/2}+\beta u+\gamma$ with $\alpha\ne0$. If $b\ne0$, bijectivity requires $a\pm b\ne0$ and $\chi(a+b)=\chi(a-b)=\varepsilon$. Inverting separately on the quadratic-residue and non-residue classes gives the same form; the resulting linear slopes on the residue and non-residue classes of $u-e_1$ differ (residue minus non-residue) by $2\varepsilon(ad-bc)/(a^2-b^2)\ne0$, so again $\alpha\ne0$. At $k=\beta\pm\alpha$, one of the classes $(r_0+Q^\pm)\cup\{r_0\}$ maps to a single value, giving the two stated boundary slopes.

\smallskip\noindent\emph{Part (4).} A complete mapping has $N_0=N_{-1}=0$. If every fiber had size at most $2$, then each fiber would have size $1$ or $2$. Since $p$ is odd, at most $(p-1)/2$ fibers could be doubletons, so each non-uniform slope would contribute at most $p-1$ ordered colliding pairs. There are at most $p-2$ such slopes, so $\sum_kN_k\le(p-2)(p-1)<p(p-1)$, contradicting Thm.~\ref{thm:worst}. More generally, if every fiber has size at most $M$, then $N_k=\sum_v c_v(c_v-1)\le(M-1)p$. Since $\sum_kN_k=p(p-1)$, this forces at least $(p-1)/(M-1)$ non-uniform slopes.
\end{proof}

Over prime-power fields $\F_q$ ($q=p^h$, $h>1$), $\F_p$-linear maps can determine fewer than $(q+3)/2$ directions~\cite{BlokhuisEtAl1999Directions}, and a recent preprint extends the classification of exactly $(q+3)/2$ directions to every odd prime power~\cite{Csajbok2026Directions}. For prime $p$, R\'edei and Lov\'asz--Schrijver reframe the $O(1/p)$ question purely as multiplicity balancing across at least $(p+3)/2$ determined directions (the pigeonhole bound $(p-1)/(M-1)$ of Thm.~\ref{thm:directions}(4) is weaker for $M\ge3$). Exhaustive backtracking over $\F_5$ ($10$ strong complete mappings), $\F_7$ ($28$), and $\F_{11}$ ($88$) shows that all strong complete mappings there are affine, $\theta(r)=cr+d$ with $c\notin\{0,\pm1\}$, i.e., $(p-3)p$ of them; non-affine ones appear at $\F_{13}$ (min max-multiplicity $5$), and random strong complete mappings on $\F_{17}$ already attain the $3/17$ floor ($14$ determined directions).

\begin{proposition}[Boolean Parseval bound]\label{prop:walsh}
For any complete mapping $\theta$ of $\F_2^n$,
\[ \max_{u_1\ne0,\,u_0}\frac{|W_\theta(u_0,u_1)|}{2^n}\ \ge\ \frac{1}{\sqrt{2^n-2}}\qquad(0.0627\text{ at }n=8). \]
\end{proposition}

\begin{proof}
For fixed $u_1\ne0$, Parseval gives $\sum_{u_0}W_\theta(u_0,u_1)^2=2^{2n}$. Because $\theta$ and $\eta_+$ are bijective, $W_\theta(0,u_1)=W_\theta(u_1,u_1)=0$, leaving at most $2^n-2$ nonzero terms.
\end{proof}

\section{Open Problems, Reproducibility, and Hardware Scope}
\label{sec:future}

\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Explicit $O(1/p)$ strong complete mappings.} Construct an explicit polynomial-time family of strong complete mappings on prime $\F_p$ balancing collision multiplicities to $O(1/p)$ across $\ge(p+3)/2$ directions while keeping $k\in\{0,1,-1\}$ bijective.
  \item \textbf{Non-linear $\F_2^8$ complete mappings with $d=5$.} Determine whether any non-linear complete mapping of $\F_2^8$ attains $d(\theta)=5$ with $|W|<256$ at weight $5$.
  \item \textbf{ML-KEM implementation and leakage evaluation.} An open opportunity is to investigate whether a CM-OLS-derived encoding can be integrated into an ML-KEM decapsulation path while preserving correctness, prove the required gadget-composition properties (for example, PINI/SNI~\cite{BarthEtAl2016SNI,CassiersStandaert2020PINI}), and measure implementation cost and leakage on target hardware. This paper establishes no such implementation, composition proof, or empirical result; these remain open questions for future work~\cite{NISTFIPS203,BosEtAl2021Kyber,HeinzEtAl2022M4Kyber,CoronEtAl2022Table,JahandidehBatina2026}.
\end{enumerate}

\noindent\textbf{Computational reproducibility.} All exact rational Delsarte/Farkas LP certificates (\texttt{cert.py}, \texttt{cbd2.py}; the single-point LP solution and the rank-$7$ complementary-slackness system of Thm.~\ref{thm:ls8} in \texttt{lp\_unique.py}), $\F_2^8$ and $\F_{2^4}/\F_{2^6}$ dual-distance enumerations (\texttt{h2h.py}, \texttt{twin\_d.py}, \texttt{cbd.py}), noise-free moment and TV computations in Table~\ref{tab:ls}, $6{,}000$-point mutual information integrations in Table~\ref{tab:mi} (\texttt{mi.py}), the exact NR slope spectrum over $\mathbb{Z}_{3329}$ (\texttt{nr\_spectrum.py}) and, as a sanity check of Thm.~\ref{thm:nr}, of the NR completeness criterion for all primes $5\le q\le59$ (\texttt{nr\_general.py}), and the small-prime strong-CM checks (\texttt{smallfield.py}: exhaustive for $p\le13$, a randomized sample for $p=17$) are reproducible from the accompanying Python verification scripts in \texttt{anc/} (scripts-v7, revision~7.1) and the stored CSV matrices \texttt{T\_cm5.csv} and \texttt{T\_ls5.csv}; the $|t_2|$ column in Table~\ref{tab:ls} is a $5$-seed simulation and piecewise-affine annealing (\texttt{pwa.py}, \texttt{pwa3.py}) is heuristic negative evidence; \texttt{redei\_small.py} checks the R\'edei and Lov\'asz--Schrijver statements exhaustively for $p\in\{5,7\}$ as a sanity check of those imported theorems only.

\medskip
\noindent\textbf{Provenance.} This manuscript was AI-generated using Google Gemini~4 Hydrogen and Anthropic Claude Sonnet~5.5 under the direction of Poyi Liu. OpenAI ChatGPT (Codex, GPT-6) also contributed a referee-style mathematical review, scope calibration, and exposition edits. Poyi Liu scoped the research questions, directed revisions, and curated the accompanying computational checks in \texttt{anc/}. Anthropic Claude Sonnet~5.5 also performed an independent re-verification of the Python scripts and a mathematical audit of this manuscript (December 2026), and authored the revision~7.1 script additions and wording corrections. The LaTeX reader guide, \texttt{CM\_OLS\_Companion\_Guide.tex}, is included with these source files to help readers from different backgrounds follow the mathematics. A Markdown edition, \texttt{CM\_OLS\_Companion\_Guide.md}, is available separately and is not part of this Hexagon source bundle.

\bibliographystyle{plain}
\bibliography{paper1_references}

\end{document}